\documentclass{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{upquote}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}

\newcommand\ints{{\mathbb Z}}

\newtheorem{theorem}{Theorem}

\title{A connected graph with three eigenvalues and four degrees}
\author{Krystal Guo}
\address{Korteweg-de Vries Institute for Mathematics, University of Amsterdam,  1098 XG Amsterdam, The Netherlands}
\email{k.guo@uva.nl}

\begin{document}

\begin{abstract}
We answer a question of Dom de Caen in the negative by exhibiting a connected graph with three distinct adjacency eigenvalues and four distinct degrees. The graph has $140$ vertices, eigenvalues $64$, $8$ and $-4$, and degrees $40$, $50$, $82$ and $104$; its partition into degree classes is equitable. We also give three further graphs with these properties; the four graphs are pairwise non-isomorphic.
\end{abstract}

\maketitle

Dom de Caen asked whether a connected graph with three distinct adjacency eigenvalues must have at most three distinct degrees (see~\cite{dCvDS99} and Problem~9 of~\cite{vD05}). This question remained open: van Dam, Koolen and Xia~\cite{vDKX15} restated it; Cheng, Gavrilyuk, Greaves and Koolen~\cite{CGGK16} noted that no examples with precisely three distinct eigenvalues and more than three distinct degrees were known; and Greaves and Yip~\cite{GY24} listed it as open (Question~1.1). Recently, Greaves and Yip~\cite{GY26} constructed new graphs with three eigenvalues and two distinct degrees from semiregular group divisible designs. Van Dam~\cite[Section~4]{vD98} showed that if a connected graph with three distinct eigenvalues has at most three distinct degrees, then the partition of its vertex set into degree classes is equitable. Theorem~\ref{thm:main} answers de Caen's question in the negative.

\begin{theorem}\label{thm:main}
There exists a connected simple graph $X$ on $140$ vertices with adjacency spectrum $\{64^{(1)}, 8^{(41)}, (-4)^{(98)}\}$ (exponents denote multiplicities) and degrees $40$, $50$, $82$, $104$ with multiplicities $6$, $96$, $32$, $6$, respectively. The partition of its vertex set into the four degree classes is equitable with quotient matrix
\[
Q = \begin{pmatrix} 4 & 32 & 0 & 4 \\ 2 & 28 & 16 & 4 \\ 0 & 48 & 28 & 6 \\ 4 & 64 & 32 & 4 \end{pmatrix},
\]
where, with the classes ordered by increasing degree, $Q(i,j)$ is the number of neighbours in class $j$ of a vertex in class $i$.
\end{theorem}

\begin{proof}
Let $X$ be the graph whose \texttt{graph6} string is \texttt{s1} in the listing in Appendix~\ref{app:listing}; it is simple, since the \texttt{graph6} format encodes simple undirected graphs~\cite{McKay}. Running this listing in SageMath~10.9~\cite{Sage} produces exactly the following output:
\begingroup\footnotesize
\begin{verbatim}
order: 140 connected: True
degrees: {40: 6, 50: 96, 82: 32, 104: 6}
charpoly: (x - 64) * (x - 8)^41 * (x + 4)^98
[ 4 32  0  4]
[ 2 28 16  4]
[ 0 48 28  6]
[ 4 64 32  4]
\end{verbatim}
\endgroup
\noindent We see from the output that $X$ has $140$ vertices, is connected, and has the degrees and multiplicities stated in Theorem~\ref{thm:main}. The \texttt{charpoly} line gives the characteristic polynomial of the adjacency matrix of $X$, computed and factored exactly over $\ints[x]$; thus $X$ has the stated spectrum. By construction, \texttt{P} is the partition of the vertex set of $X$ into its degree classes, in order of increasing degree. Since SageMath returns the quotient matrix of \texttt{P} only if \texttt{P} is equitable, the last four lines show that this partition is equitable with quotient matrix $Q$, and the result follows.
\end{proof}

The graph $X$ is not unique. The ancillary file \texttt{four-degrees-140.csv} contains the \texttt{graph6} strings of four graphs, one per line, the first of which is $X$. The ancillary file \texttt{check-all.sage} defines \texttt{s1}, \texttt{s2}, \texttt{s3}, \texttt{s4} to be these four strings and then runs
\begingroup\footnotesize
\begin{verbatim}
gs = [Graph(s1), Graph(s2), Graph(s3), Graph(s4)]
P = lambda X: [[v for v in X if X.degree(v) == k]
for k in sorted(set(X.degree()))]
f = lambda X: (X.is_connected(), sorted(X.degree()),
X.adjacency_matrix().charpoly(), X.is_equitable(P(X), quotient_matrix=True))
print(len(gs), all(f(Y) == f(gs[0]) for Y in gs),
any(Y.is_isomorphic(Z) for Y in gs for Z in gs if Y is not Z))
\end{verbatim}
\endgroup
\noindent prints \texttt{4 True False}. Thus each of the four graphs is connected and has the same degrees, characteristic polynomial and degree-class quotient matrix as $X$, and no two of them are isomorphic. We obtain that there are at least four pairwise nonisomorphic graphs with the properties in Theorem~\ref{thm:main}.

\section*{Acknowledgements}
The graph was found with the assistance of ChatGPT (OpenAI). AI tools also assisted with the literature search, the checking of the computations and the preparation of the manuscript: ChatGPT, Claude Opus~5.5 and Claude Fable~5.2 (Anthropic), and Gemini~4 Neon through Antigravity (Google). The author verified the computations and takes full responsibility for the content of this paper.

\appendix
\section{The listing}\label{app:listing}
\noindent\begin{minipage}{\linewidth}
The string \texttt{s1}, wrapped over $21$ lines, is the \texttt{graph6} string of $X$; it has $1626$ characters.

\medskip
\begingroup\footnotesize
\begin{verbatim}
s1 = (
r"~?AK]~pOgiDPPAaIaDPDCOgaIaGTCPPCOgaGiGaDPCOseuCk[wEZHMHfELBEuQPHrbAEqRYGfEMSOr"
r"XHcPKwpaGYRZGaHWxpCOuQZCPCwpqGaELkeGaHM[XCPPOIDJ?AID?lG?a_SIU?HDA_Uc?SOoQ?BQQH"
r"GK?CkIGWH?@haPH@_?dcSQD?_CkPGoIC?LGaaOgC?dgaP_SG?YSPPC_os_@CQGoQQo?GaaH@`h?GaH"
r"CWHHW?PCSKk?OIDHlaRQ?GSApraEU?GDAZHMQYO@A_XpbSG?sb@GZXHH?CkQB@rbA`?EcWHKcuaQ?H"
r"WcEKWxPO_Ck`OJXHcQO?soIDMKWa`?HXA_XLkaHG?YWDAWxpCSJQ?C_pcepCQSk?B@HbFGaIDh?AOW"
r"LkeGaQd_?WHBfEPCTD?gS?J?gSk?IID?g@QD?lG?g@OhOAgDAd_ASA_U_@SI@YO@S@OIg@OoQ?BQQ_"
r"IDS?IQB?@JAgSIA_@P_c?EeHQ_SD?IH@_?dcTA`O?l?`OG@JCQd?g@Q`?gO?saI_I@OhOOgC?dgaS@"
r"OgDgGDA?EdCT?ID@Q_QBBQ?CPI@OIAs?oQQo?GaggD?DgAOWYOAGaSSI?IS@_cd_@CPKS?JOICk?OI"
r"DHlca_DID?s_AD?k[wWS?gDAhW?_SHkcyQ_@OgDYO@A_XpbRA_D@OI?LGoQEuQSd?A_gS?QpGKFMKH"
r"a_@TA_?EcWHKcuacS?i_S?AUH@bEMSR?JOID??QqD?lcePQ@Q`OI??soIDMKWaWAd?I@OAUOgERZGa"
r"c@Y?DA_@h_SHbfCPK@Q_A`RQ?C_pcepCS_JO@OJJ??oQWpqGaW@YA_SEc?H@_uqWaIOISDA_d_?WHB"
r"fEPCOEE]WXx`feE]WXx`f_EE]WXw]WXx`feE]WW?{orrBorrBNBrBNKK?NKK{orrBNKNBNKK{?EWXe"
r"]XeEXfeX`eXxf_X`eXx`feX`eXxeWX}?K{rKK{orK{orrKor{?K{rKKrNKrBNKKrNK{?QslQsklJSl"
r"JJQtJQ~wClJJQsslLJQlJQlJV}?YUdYUhYUUdhhYYUd~o@hYYUdYUdYUhYUUdj~?DJQqslQsklJSlJ"
r"JQv~wAslQslQsjQsjQsslN~w@YUedhUdiUdiUdYUf~{?hYThYThYYUdYUhYU~~?F_F~w@w@~}?]?^~"
r"_F~~_@~`~_F_F_F}F}?@~~~}?B~??~o~o~oBoBoB~~~{?{?{?~o~o?N{N{N{?~~{?]F``w^}?]F``w"
r"^_F~~~w?]Fw]E?^~`wF`wF}F~~}?Bo{{NN{?Bo{{NN?N~~~oBo{Bo{?N{NB{NBB~B~~~?EF`}?^w]E"
r"F`~w@w]F~~~wEF``~`w]@w]?F}F`~~~~w?{N?~oBo~BooB~{NB~~~{?NBroBo{NNBr~??{N~~~~?F}"
r"?]F``w^_F}F``w^~~~~_^w?F`xw]]?]F`xw]^~~~}??N{NB{NBB~Bo{Bo{~~~~{??N~o{Bo{B~?NB{"
r"NB~~~~{F~~~~~yiiiijTTQii~~~~~x~~~~~~TTTTTIijTTV~~~~}riihTT^~~~~|TTTTT~~~~~~LTT"
r"Yii~~~~~yiiiij~~~~~vaiiiijTTQii~~~~~~~~~~~~dTTTTSiilTT^~~~~~~~~~~w"
)
X = Graph(s1)
d = X.degree()
D = sorted(set(d))
P = [[v for v in X if X.degree(v) == k] for k in D]
print("order:", X.order(), "connected:", X.is_connected())
print("degrees:", {k: d.count(k) for k in D})
print("charpoly:", X.adjacency_matrix().charpoly().factor())
print(X.is_equitable(P, quotient_matrix=True))
\end{verbatim}
\endgroup
\end{minipage}

\end{document}